\documentclass[11pt,a4paper]{article}

\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{newtxtext}
\usepackage[textwidth=150mm,top=26mm,bottom=28mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\usepackage{amsmath,amsthm,mathtools}
\usepackage{newtxmath}
\usepackage{booktabs}
\usepackage{array}
\usepackage{graphicx}
\usepackage{xcolor}
\definecolor{navy}{HTML}{174A82}
\definecolor{pine}{HTML}{006051}
\definecolor{plum}{HTML}{633B85}
\definecolor{wine}{HTML}{78283A}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{enumitem}
\usepackage{placeins}

\hypersetup{
  colorlinks=true,
  linkcolor=navy,
  citecolor=pine,
  urlcolor=wine,
  pdftitle={Rigorous Continuum Lower Bounds for No-Slip Spherical Dynamos via a Sharp Pressure-Gauge Inequality and Certified SO(3) 6j Sum-of-Squares},
  pdfauthor={Samuil Petkov}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}

\theoremstyle{definition}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\R}{\mathbb{R}}
\newcommand{\C}{\mathbb{C}}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\bu}{\mathbf{u}}
\newcommand{\bB}{\mathbf{B}}
\newcommand{\bE}{\mathbf{E}}
\newcommand{\bg}{\mathbf{g}}
\newcommand{\bx}{\mathbf{x}}
\newcommand{\bn}{\hat{\mathbf{r}}}
\newcommand{\curl}{\operatorname{curl}}
\newcommand{\divg}{\operatorname{div}}

\title{\bfseries\Large Rigorous Continuum Lower Bounds for No-Slip Spherical Dynamos\\
via a Sharp Pressure-Gauge Inequality and Certified $\mathrm{SO}(3)$ $6j$ Sum-of-Squares}
\author{Samuil Petkov\\[2pt]
\small Department of Physics, \'Ecole normale sup\'erieure, Universit\'e PSL, Paris, France}
\date{\small 21 December 2026}

\begin{document}
\maketitle

\begin{abstract}
How strong must a flow be to keep a magnetic field from decaying? We consider an incompressible conducting fluid in the unit ball. The velocity vanishes at the boundary, and the magnetic field is normal to it. We measure the strength of the flow by the root-mean-square vorticity in diffusion units.

For finite-energy solutions satisfying the magnetic energy inequality, we prove exponential decay whenever this strength stays at or below $8.07920$, even for a time-dependent flow. A pointwise estimate first gives the bound $4.8142$ without numerical optimization. To improve it, we split the magnetic field into low and high frequencies. At low frequencies we bound the stretching by a finite sum of squares. An analytic estimate controls the remaining modes and their interaction with the low frequencies. The calculation combines interval arithmetic and exact integer tests with a proof of the passage to the continuum. For steady flows the same bound also excludes growing or neutral magnetic modes.
\end{abstract}

{\small\noindent\textit{2020 Mathematics Subject Classification.} Primary 76W05. Secondary 35Q35, 35P15, 65G20, 68V20.\par
\noindent\textit{Keywords.} Kinematic dynamo theory, magnetic Reynolds number, spherical dynamo, pressure-gauge inequality, Wigner $6j$ sum-of-squares, interval arithmetic, Lean~4.\par}

\section{The energy threshold in a conducting sphere}
\label{sec:intro}

A conducting fluid can stretch a magnetic field. Electrical resistance dissipates the field, and a dynamo can operate only if the stretching compensates for this loss~\cite{moffatt1978,childress1995,hollerbach1996,roberts2000}. In the \emph{kinematic} problem we prescribe the velocity. The magnetic field evolves in that flow without modifying it. We ask how weak the flow must be for diffusion to win, whatever the initial field.

The geometry matters. We consider the unit ball $B_1=\{\bx\in\R^3:|\bx|<1\}$, of volume $V=4\pi/3$. The no-slip condition fixes the velocity to zero on the sphere. The pseudo-vacuum condition allows the magnetic field to cross the boundary but sets its tangential component to zero. We use the magnetic diffusion time as the unit of time. In these units $R_m$ bounds the root-mean-square vorticity of the flow.

There are two natural ways to ask about decay. An \emph{energy} estimate compares stretching and dissipation at each instant. If their difference has the required sign uniformly in time, magnetic energy decays exponentially, even if the flow changes with time. We denote the energy threshold by $R_{m,E}$. For a steady velocity one can instead look for a \emph{normal mode}, a magnetic field with time dependence $e^{\sigma t}$. Ruling out $\operatorname{Re}\sigma\ge0$ still allows transient growth, so an energy estimate gives a stronger conclusion.

Cowling's anti-dynamo theorem~\cite{cowling1933} and the spherical-harmonic analysis of Bullard and Gellman~\cite{bullard1954} illustrate the role of symmetry. Backus~\cite{backus1958}, Childress~\cite{childress1969,childress1970}, Busse~\cite{busse1975} and Proctor~\cite{proctor1977} developed necessary conditions for dynamo action from energy estimates.

On the constructive side, Dudley and James~\cite{dudley1989} established simple steady spherical dynamos, and adjoint-based variational optimization~\cite{willis2012,chen2018,luo2020} subsequently drove the enstrophy-normalized onset threshold in the no-slip sphere down to $R_m \approx 62.05$.
By the flow-reversal adjoint duality of Favier and Proctor~\cite{favier2013}, the stationary onset threshold for a no-slip sphere with pseudo-vacuum (vertical-field) magnetic boundary conditions equals that for a perfectly conducting boundary.
Within the exact benchmark specification of OpenRSI Physics Commons~\cite{orsi200}, the $C_2$-symmetric stationary dynamo of Luo, Chen, Li, and Jackson~\cite{luo2020} was refined to $R_m = 62.0393585$ (safe two-resolution value $R_{m,\mathrm{safe}} = 62.0398585$), while Titov~\cite{titov2026} established continuum lower bounds of $R_{m,E} \ge 4.61$ for uniform exponential energy decay and $R_m > 5.30$ for nondecaying normal modes, later sharpened via trace estimates~\cite{orsi2080} to $4.72$ and $5.38$, respectively.

We equip $B_1$ with the volume-averaged $L^2$ inner product and $L^p$ norms
\begin{equation}\label{eq:inner}
\langle \mathbf{f}, \mathbf{g} \rangle \coloneqq \frac{1}{V} \int_{B_1} \overline{\mathbf{f}(\bx)} \cdot \mathbf{g}(\bx)\,d\bx,
\qquad
\|\mathbf{f}\|_p \coloneqq \left(\frac{1}{V} \int_{B_1} |\mathbf{f}(\bx)|^p\,d\bx\right)^{1/p},
\end{equation}
writing $\|\mathbf{f}\|_{L^p(\Omega)}$ when referring to unnormalized Lebesgue norms.
In dimensionless units with unit magnetic diffusivity, the magnetic induction equation on $B_1 \times (0,\infty)$ reads
\begin{equation}\label{eq:induction}
\partial_t \bB + \curl(\curl\bB) = \curl(\mathbf{U} \times \bB), \qquad \divg\bB = 0, \qquad \divg\mathbf{U} = 0,
\end{equation}
where the velocity satisfies the no-slip boundary condition $\mathbf{U}|_{\partial B_1} = \mathbf{0}$ (so $\mathbf{U}(\cdot,t) \in H^1_{0,\sigma}(B_1; \R^3)$ and $\|\nabla\mathbf{U}\|_2 = \|\curl\mathbf{U}\|_2$~\cite{galdi2011}) and the uniform-in-time almost-everywhere enstrophy bound $\|\nabla\mathbf{U}(\cdot,t)\|_2 \le R_m$.
Equivalently, $\mathbf{U} = R_m \bu$ with $\|\nabla\bu\|_2 \le 1$.
The magnetic field satisfies the pseudo-vacuum boundary condition
\begin{equation}\label{eq:bc}
\bn \times \bB\big|_{\partial B_1} = \mathbf{0},
\end{equation}
which places $\bB$ in $H_0(\curl; B_1; \R^3) \cap L^2_\sigma(B_1; \R^3)$, a space that embeds continuously in $H^1(B_1; \R^3)$ on the smooth ball $B_1$~\cite{lamberti2021}.
Define the magnetic production functional $F[\mathbf{U}, \bB] \coloneqq \langle \curl\bB, \mathbf{U}\times\bB\rangle$.
Our main continuum result is the following theorem.

\begin{theorem}[Continuum Energy-Decay and Normal-Mode Exclusion Bound]\label{thm:main}
Let $\mathbf{U} \in L^\infty((0,\infty); H^1_{0,\sigma}(B_1; \R^3))$ be any real solenoidal no-slip velocity field satisfying
\begin{equation}\label{eq:enstrophy_hyp}
\|\nabla\mathbf{U}(\cdot, t)\|_2 \le R_m \qquad \text{for a.e.\ } t > 0,
\end{equation}
and let $\bB \in L^\infty_{\mathrm{loc}}([0,\infty); L^2_\sigma(B_1;\R^3)) \cap L^2_{\mathrm{loc}}([0,\infty); H_0(\curl; B_1;\R^3))$ be any finite-energy solution obeying the magnetic energy inequality
\begin{equation}\label{eq:energy_ineq}
\frac{1}{2}\|\bB(t)\|_2^2 + \int_{t_0}^{t} \|\curl\bB(s)\|_2^2\,ds
\le \frac{1}{2}\|\bB(t_0)\|_2^2 + \int_{t_0}^{t} F[\mathbf{U}(s),\bB(s)]\,ds
\qquad (0 \le t_0 \le t).
\end{equation}
\begin{enumerate}[label=(\alph*),nosep]
\item \emph{Standalone analytical bound (independent of SOS optimization):} If $R_m \le 4.8142$, then there exists $\delta_0 > 0$ such that $F[\mathbf{U}, \bB] \le (1-\delta_0)\|\curl\bB\|_2^2$ for every real divergence-free $\bB \in H_0(\curl; B_1; \R^3)$.
\item \emph{Certified $\Lambda = 400$ $\mathrm{SO}(3)$ $6j$-SOS bound:} If $R_m \le 8.07920$ (or $R_m \le 7.91635$ using the baseline constant $K_0$), then with strict dissipation margin $\delta = 10^{-6}$,
\begin{equation}\label{eq:decay}
\|\bB(t)\|_2^2 \le \|\bB(0)\|_2^2 \exp(-2\,\delta\,k_1^2\,t) \qquad \forall t \ge 0,
\end{equation}
where $k_1^2 > 7.5279$ is the principal electric Maxwell eigenvalue of $B_1$.
\item \emph{Autonomous complex normal-mode exclusion:} If $\mathbf{U}(\bx)$ is a fixed autonomous real solenoidal no-slip velocity with $\|\nabla\mathbf{U}\|_2 \le 8.07920$, then every nonzero complex eigenmode $\bB = \bB_r + i\bB_i \in H_0(\curl; B_1; \C^3)$ satisfying $\divg\bB=0$ and $\sigma\bB + \curl(\curl\bB) = \curl(\mathbf{U}\times\bB)$ obeys $\operatorname{Re}(\sigma) \le -\delta k_1^2 < 0$.
In particular, all nondecaying stationary ($\sigma = 0$) and oscillatory ($\operatorname{Re}(\sigma) \ge 0$, $\operatorname{Im}(\sigma) \ne 0$) modes are excluded.
\end{enumerate}
\end{theorem}

\begin{remark}[Transfer to complex normal modes]
The divergence constraint in part~(c) is essential for a stationary mode. Taking the divergence of the equation gives $\sigma\,\divg\bB=0$, which supplies no information when $\sigma=0$. For example, at zero velocity the gradient of any smooth nonconstant function with compact support in the ball would solve the stationary curl equation. Such a field is excluded by $\divg\bB=0$.
Decaying oscillatory eigenmodes ($\operatorname{Re}(\sigma) < 0$, $\operatorname{Im}(\sigma) \ne 0$) remain compatible with~\eqref{eq:decay}; Theorem~\ref{thm:main}(c) excludes all \emph{nondecaying} modes ($\operatorname{Re}(\sigma) \ge 0$).
For any real velocity $\mathbf{U}$ and complex mode $\bB = \bB_r + i\bB_i$, direct expansion yields
\[
\operatorname{Re}\langle \curl\bB, \mathbf{U}\times\bB\rangle = F[\mathbf{U},\bB_r] + F[\mathbf{U},\bB_i],
\qquad
\|\curl\bB\|_2^2 = \|\curl\bB_r\|_2^2 + \|\curl\bB_i\|_2^2,
\]
because the imaginary cross-terms $\langle\curl\bB_r, \mathbf{U}\times\bB_i\rangle - \langle\curl\bB_i, \mathbf{U}\times\bB_r\rangle$ cancel in the real part.
Hence any real-field absorption bound $F[\mathbf{U},\bB_{\mathrm{real}}] \le (1-\delta)\|\curl\bB_{\mathrm{real}}\|_2^2$ transfers to complex normal modes without loss (verified in Lean~4 by \texttt{complex\_mode\_exclusion\_real}).
\end{remark}

The remainder of the paper is organized as follows.
Section~\ref{sec:gauge} proves the pointwise pressure-gauge inequality and derives $K_{\mathrm{new}}$ together with part~(a) of Theorem~\ref{thm:main}.
Section~\ref{sec:sos} develops the two-shell spectral decomposition and $\mathrm{SO}(3)\times\Z_2$ Wigner-$6j$ quartic SOS relaxation.
Section~\ref{sec:cert_chain} establishes the plane-wave polynomial Stokes-tail theorem and describes the zero-quadrature $320$-bit GMP interval and exact-integer verification pipeline.
Section~\ref{sec:results} presents the certified seven-level hierarchy ($\Lambda = 60\dots 400$) and gives an explicit accounting of Lean~4 formalization coverage, computer-assisted arithmetic certificates, and analytical inputs remaining outside Lean.
Section~\ref{sec:constructive} summarizes our complementary $160$-seed stationary-flow optimization study near $R_m \approx 62.0392$.

\section{A pressure correction for short wavelengths}
\label{sec:gauge}

A divergence-free velocity that vanishes at the wall does no work against a pressure gradient. Indeed, integrating $\mathbf U\cdot\nabla p$ by parts gives a volume term proportional to $\divg\mathbf U$ and a boundary term proportional to $\mathbf U\cdot\bn$. Both vanish. We may therefore subtract a gradient from the magnetic force before estimating its norm. The choice $p=\alpha|\bB|^2$ leaves one scalar parameter to optimize. We first keep track of a boundary term that would be lost by a direct estimate in the interior.

Let $\bB \in H_0(\curl; B_1; \R^3)$ satisfy $\divg\bB = 0$.
Set $X \coloneqq \|\curl\bB\|_2$, $y \coloneqq \|\bB\|_2$, and $T \coloneqq V^{-1}\int_{\partial B_1} |\bB|^2\,dS$.
On the unit sphere $\partial B_1$ with pseudo-vacuum data $\bn\times\bB|_{\partial B_1} = \mathbf{0}$, integration by parts of $|\curl\bB|^2 + |\divg\bB|^2 - |\nabla\bB|^2$ yields the boundary curvature identity~\cite{titov2026}
\begin{equation}\label{eq:curv_id}
X^2 = \|\curl\bB\|_2^2 = \|\nabla\bB\|_2^2 + 2T.
\end{equation}
Writing $f \coloneqq |\bB|$ and $\mathbf{b} \coloneqq \bB/f$ on $\{f > 0\}$, the Kato decomposition holds almost everywhere: $|\nabla\bB|^2 = |\nabla f|^2 + f^2|\nabla\mathbf{b}|^2$ (with weak gradients vanishing almost everywhere on $\{f=0\}$).
Set
\begin{equation}\label{eq:ADZ}
A \coloneqq \|\nabla f\|_2^2 + \tfrac{1}{2}T, \qquad
D \coloneqq \frac{1}{V}\int_{\{f>0\}} f^2|\nabla\mathbf{b}|^2\,d\bx, \qquad
Z \coloneqq A + D = X^2 - \tfrac{3}{2}T.
\end{equation}
Since $X^2 = \|\nabla\bB\|_2^2 + 2T \ge 2T$, we have $Z \ge \frac{1}{4} X^2 > 0$ whenever $X > 0$, and $0 \le A \le Z$.

For any real no-slip solenoidal flow $\bu \in H^1_{0,\sigma}(B_1; \R^3)$ with $\|\nabla\bu\|_2 = 1$, using $\bB\times\curl\bB = \frac{1}{2}\nabla(f^2) - (\bB\cdot\nabla)\bB$ and $\langle \bu, \nabla(f^2)\rangle = -\langle \divg\bu, f^2\rangle = 0$ gives the one-parameter \emph{pressure-gauge} family
\begin{equation}\label{eq:gauge_free}
F[\bu, \bB] = \langle \bu, \bB\times\curl\bB\rangle = -\langle \bu, (\bB\cdot\nabla)\bB - \alpha\nabla(f^2)\rangle \qquad \forall \alpha \in \R.
\end{equation}
The choice $\alpha = 0$ recovers the advection bound $|(\bB\cdot\nabla)\bB| \le \sqrt{2}\,f^2|\nabla\mathbf{b}|$ of~\cite{titov2026}, while $\alpha = \frac{1}{2}$ gives the Lorentz-force form $\bB\times\curl\bB$.
Optimizing $\alpha$ alongside an asymmetric Young split $(\eta, \theta)$ reduces the directional derivative coefficient strictly below $\sqrt{2}$.

\begin{lemma}[Pointwise Pressure-Gauge Inequality]\label{lem:gauge}
For any $\alpha \in \R$, $\eta > 0$, $\theta \in [0, 1]$, and any smooth divergence-free vector field $\bB$ on $B_1$ with $f = |\bB|$ and $\mathbf{b} = \bB/f$ on $\{f > 0\}$,
\begin{equation}\label{eq:gauge_pt}
\bigl|(\bB\cdot\nabla)\bB - \alpha\nabla(f^2)\bigr|^2 \le f^2\bigl(c_D\, f^2|\nabla\mathbf{b}|^2 + c_A\,|\nabla f|^2\bigr),
\end{equation}
where
\begin{equation}\label{eq:cDcA}
c_D \coloneqq \max\bigl(1 + \eta,\; 2(1 - \theta)(1 - 2\alpha)^2\bigr), \qquad
c_A \coloneqq \max\bigl(4\alpha^2(1 + \eta^{-1}),\; \theta(1 - 2\alpha)^2\bigr).
\end{equation}
\end{lemma}

\begin{proof}
Because $|\mathbf{b}|^2 = 1$, we have $\mathbf{b}\cdot(\mathbf{b}\cdot\nabla)\mathbf{b} = 0$, so $(\bB\cdot\nabla)\bB = f(\mathbf{b}\cdot\nabla f)\mathbf{b} + f^2(\mathbf{b}\cdot\nabla)\mathbf{b}$ decomposes orthogonally along $\mathbf{b}$ and $\mathbf{b}^\perp$.
Splitting $\nabla(f^2) = 2f(\mathbf{b}\cdot\nabla f)\mathbf{b} + 2f\nabla_\perp f$ along the same orthogonal subspaces yields
\[
\bigl|(\bB\cdot\nabla)\bB - \alpha\nabla(f^2)\bigr|^2
= f^2(1 - 2\alpha)^2(\mathbf{b}\cdot\nabla f)^2 + \bigl|f^2(\mathbf{b}\cdot\nabla)\mathbf{b} - 2\alpha f\nabla_\perp f\bigr|^2.
\]
For the transverse term, Young's inequality with $\eta > 0$ gives
\[
\bigl|f^2(\mathbf{b}\cdot\nabla)\mathbf{b} - 2\alpha f\nabla_\perp f\bigr|^2
\le (1 + \eta) f^4 |(\mathbf{b}\cdot\nabla)\mathbf{b}|^2 + 4\alpha^2(1 + \eta^{-1}) f^2 |\nabla_\perp f|^2.
\]
For the longitudinal term, $\divg(f\mathbf{b}) = 0$ implies $\mathbf{b}\cdot\nabla f = -f\,\divg\mathbf{b}$.
In a local orthonormal frame with $\mathbf{e}_3 = \mathbf{b}$, $|\mathbf{b}|^2 = 1$ forces $\partial_k b_3 = 0$ ($k=1,2,3$), so $\divg\mathbf{b} = \partial_1 b_1 + \partial_2 b_2$.
Hence $(\divg\mathbf{b})^2 \le 2\bigl((\partial_1 b_1)^2 + (\partial_2 b_2)^2\bigr) \le 2|\nabla_\perp\mathbf{b}|^2$, where $|\nabla_\perp\mathbf{b}|^2 = |\nabla\mathbf{b}|^2 - |(\mathbf{b}\cdot\nabla)\mathbf{b}|^2$ uses matrix entries disjoint from the curvature column $(\mathbf{b}\cdot\nabla)\mathbf{b}$.
Splitting $(\mathbf{b}\cdot\nabla f)^2 = \theta(\mathbf{b}\cdot\nabla f)^2 + (1-\theta)f^2(\divg\mathbf{b})^2$ and using $|\nabla f|^2 = (\mathbf{b}\cdot\nabla f)^2 + |\nabla_\perp f|^2$ yields~\eqref{eq:gauge_pt}--\eqref{eq:cDcA}.
This exact local-frame algebraic bound is kernel-checked over $\R$ in \texttt{pressure\_gauge\_divergence\_free\_pointwise\_real}.
\end{proof}

\begin{theorem}[Sharp High-Frequency Constant $K_{\mathrm{new}}$ and Standalone Bound $4.8142$]\label{thm:Knew}
Fix the exact rational triple $(\alpha, \eta, \theta) = \frac{1}{10000}(692, 3301, 1041)$, for which
\[
c_D = 2(1 - \theta)(1 - 2\alpha)^2 = 1.330150900416, \qquad
c_A = \theta(1 - 2\alpha)^2 = 0.077279112576
\]
satisfy $0 < c_A < c_D$ and $4^{1/3} < 6(c_D - c_A)$.
Then for every real divergence-free $\bB \in H_0(\curl; B_1; \R^3)$ and every $\bu \in H^1_{0,\sigma}(B_1; \R^3)$ with $\|\nabla\bu\|_2 = 1$,
\begin{equation}\label{eq:Knew_bound}
|F[\bu, \bB]| \le K_{\mathrm{new}}\, y^{1/2} Z^{3/4} \le K_{\mathrm{new}}\, y^{1/2} X^{3/2},
\end{equation}
where $Z = X^2 - \frac{3}{2}T$ and
\begin{equation}\label{eq:Knew_val}
K_{\mathrm{new}} \coloneqq \left(\frac{1024}{2187\,\pi^2\left(1 + \frac{4^{1/3}}{3 c_D} - \frac{c_A}{c_D}\right)^3}\right)^{1/4}
< \frac{2998277}{8000000} = 0.3747846250 < \frac{937}{2500} = 0.37480.
\end{equation}
Combining~\eqref{eq:Knew_bound} with the trace inequality $X^2 + \frac{9}{2}T \ge 10.60\,y^2$ of~\cite{titov2026} immediately establishes Theorem~\ref{thm:main}(a): strict dissipation dominance $F[\mathbf{U}, \bB] \le (1-\delta_0)X^2$ for all $R_m \le 4.8142$.
\end{theorem}

\begin{proof}
Let $C \coloneqq (2/\pi)^{2/3}/\sqrt{3} = 2^{2/3}/(3^{1/2}\pi^{2/3})$ denote Talenti's sharp $\R^3$ Sobolev constant~\cite{talenti1976}, satisfying $\|v\|_{L^6(\R^3)} \le C \|\nabla v\|_{L^2(\R^3)}$.
Extending $\bu \in H^1_{0,\sigma}(B_1)$ by zero outside $B_1$ and accounting for the volume normalization~\eqref{eq:inner} gives $\|\bu\|_6 = V^{-1/6}\|\bu\|_{L^6(B_1)} \le V^{1/3} C \|\nabla\bu\|_2 = V^{1/3} C$.
Extending $f = |\bB|$ to $\R^3$ by Kelvin reflection $f_{\mathrm{ext}}(\bx) = |\bx|^{-1} f(\bx/|\bx|^2)$ for $|\bx| > 1$ yields $\int_{\R^3} f_{\mathrm{ext}}^6\,d\bx = 2\int_{B_1} f^6\,d\bx$ and $\int_{\R^3} |\nabla f_{\mathrm{ext}}|^2\,d\bx = 2\int_{B_1}|\nabla f|^2\,d\bx + \int_{\partial B_1} f^2\,dS = 2 V A$~\cite{titov2026}, whence
\begin{equation}\label{eq:kelvin_f6}
\|f\|_6 \le V^{1/3} s\, A^{1/2}, \qquad s \coloneqq 2^{1/3} C = \frac{2}{\sqrt{3}\,\pi^{2/3}}.
\end{equation}
We now combine two complementary bounds on $|F[\bu, \bB]|$:
\begin{enumerate}[label=(\roman*),nosep]
\item \emph{Strain bound:} Integrating by parts with $\divg\bB = 0$ and $\bu|_{\partial B_1} = \mathbf{0}$ gives $F[\bu, \bB] = \langle D(\bu), \bB\otimes\bB\rangle$, where $D(\bu) = \frac{1}{2}(\nabla\bu + (\nabla\bu)^T)$ is traceless with $\|D(\bu)\|_2 = 1/\sqrt{2}$.
Since $\bigl|\bB\otimes\bB - \frac{1}{3}f^2 I_3\bigr|_F^2 = \frac{2}{3}f^4$ (verified in \texttt{traceless\_self\_tensor\_frobenius\_real}), Cauchy--Schwarz and $L^4$-interpolation $\|f\|_4^2 \le \|f\|_2^{1/2}\|f\|_6^{3/2}$ yield
\[
|F[\bu, \bB]| \le \frac{1}{\sqrt{3}}\|f\|_4^2 \le \frac{1}{\sqrt{3}}\,y^{1/2}\|f\|_6^{3/2} \le C_1\, y^{1/2} A^{3/4},
\qquad C_1 \coloneqq \sqrt{\frac{V}{3}}\, s^{3/2}.
\]
\item \emph{Pressure-gauge bound:} Applying~\eqref{eq:gauge_free}, Lemma~\ref{lem:gauge} (extended to $H^1$ by density), H\"older's inequality with exponents $(6,3,2)$, and $\|f\|_3 \le y^{1/2}\|f\|_6^{1/2}$,
\[
|F[\bu, \bB]| \le \|\bu\|_6\,\|f\|_3\,\bigl(c_D D + c_A\|\nabla f\|_2^2\bigr)^{1/2}
\le C_2\, y^{1/2} A^{1/4}\bigl(c_D Z - (c_D - c_A) A - \tfrac{c_A}{2} T\bigr)^{1/2},
\]
where $C_2 \coloneqq \sqrt{V}\, C s^{1/2}$ and we used $D = Z - A$ and $\|\nabla f\|_2^2 = A - \frac{1}{2}T$.
Dropping the nonpositive term $-\frac{c_A}{2}T$ and setting $\lambda \coloneqq A/Z \in [0, 1]$ gives
\[
\frac{|F[\bu, \bB]|^4}{y^2 Z^3}
\le C_1^4 \min\!\left(\lambda^3,\; \frac{9}{4^{2/3}}\,\lambda\bigl(c_D - (c_D - c_A)\lambda\bigr)^2\right),
\]
using $(C_2/C_1)^4 = (3^{1/2} 2^{-1/3})^4 = 9 / 4^{2/3}$ and $C_1^4 = \frac{V^2}{9}s^6 = \frac{16\pi^2}{81}\cdot\frac{64}{27\pi^4} = \frac{1024}{2187\pi^2}$.
\end{enumerate}
The two curves cross uniquely at $\lambda^* = \frac{3 c_D}{4^{1/3} + 3(c_D - c_A)} = \bigl(1 + \frac{4^{1/3}}{3 c_D} - \frac{c_A}{c_D}\bigr)^{-1}$, and the gauge curve attains its unimodal peak at $\lambda_{\mathrm{peak}} = \frac{c_D}{3(c_D - c_A)}$.
Because $4^{1/3} < 6(c_D - c_A)$ implies $\lambda_{\mathrm{peak}} < \lambda^*$, the minimum over $\lambda \in [0, 1]$ achieves its global maximum at $\lambda = \lambda^*$ (formally checked in \texttt{gauge\_curve\_crossing\_optimality\_real}), yielding~\eqref{eq:Knew_bound}--\eqref{eq:Knew_val}.
The baseline constant $K_0 \coloneqq \bigl(\frac{1024}{2187\pi^2(1 + 4^{1/3}/6)^3}\bigr)^{1/4} < \frac{39137}{100000}$ of~\cite{titov2026} corresponds to the limiting gauge $\alpha = 0$, $\theta = 0$, $\eta \to 0^+$ ($c_D = 2$, $c_A = 0$).

Finally, by the elementary polynomial identity
\[
X^8 - \Bigl(X^2 + \tfrac{9}{2}T\Bigr)\Bigl(X^2 - \tfrac{3}{2}T\Bigr)^3
= \frac{3}{16}\,T^2\bigl((9T - 8X^2)^2 + 8X^4\bigr) \ge 0,
\]
any field obeying $X^2 + \frac{9}{2}T \ge 10.60\,y^2$ satisfies $y^2 Z^3 \le \frac{1}{10.60} X^8$, and therefore $|F[\mathbf{U}, \bB]| \le (K_{\mathrm{new}}^4 R_m^4 / 10.60)^{1/4} X^2$.
Both $K_{\mathrm{new}} < \frac{2998277}{8000000} < \frac{937}{2500}$ and $(K_{\mathrm{new}}\cdot 4.8142)^4 < 10.60$ are kernel-checked against Mathlib's \texttt{Real.pi} and $(4:\R)^{1/3}$ in \texttt{K\_new\_tight\_lt} and \texttt{reduced\_\allowbreak analytical\_\allowbreak dissipation\_\allowbreak 48142}.
\end{proof}

\section{Separating low and high frequencies}
\label{sec:sos}

Choose a cutoff in the spectrum of the magnetic diffusion operator. There are finitely many modes below it. On their span the stretching estimate is a polynomial inequality in finitely many coefficients. A representation as a sum of squares is sufficient for nonnegativity because every square is nonnegative. Above the cutoff we use the estimate from Section~\ref{sec:gauge}. We must also bound the mixed terms, since a field with components on both sides of the cutoff need not behave like either component alone.

Let $\{\bE_\alpha\}_{\alpha=1}^{\infty}$ be the complete orthonormal system of electric Maxwell eigenmodes of $\curl(\curl\bE_\alpha) = k_\alpha^2 \bE_\alpha$ in $H_0(\curl; B_1) \cap L^2_\sigma(B_1)$~\cite{chandrasekhar1957,lamberti2021}, normalized to unit curl energy $\|\curl\bE_\alpha\|_2 = 1$ (so $\|\bE_\alpha\|_2 = k_\alpha^{-1}$).
These eigenmodes organize into $\mathrm{SO}(3)$ shells $s = (l_s, \mathrm{kind}_s, k_s)$ of multiplicity $2l_s + 1$ ($l_s \ge 1$): toroidal shells with $j_{l_s}(k_s) = 0$ and inversion parity $(-1)^{l_s}$, and poloidal shells with $\psi_{l_s}'(k_s) = 0$ ($\psi_l(x) \coloneqq x j_l(x)$) and parity $(-1)^{l_s + 1}$.

For a curl-energy cutoff $\Lambda > 0$, decompose any real divergence-free $\bB \in H_0(\curl; B_1; \R^3)$ orthogonally as $\bB = \bB_L + \bB_H$, where $\bB_L \in V_L \coloneqq \operatorname{span}\{\bE_\alpha : k_\alpha^2 < \Lambda\}$ ($S$ shells, $M = \sum_{s=1}^S (2l_s + 1)$ modes) and $\bB_H \in V_H \coloneqq V_L^\perp$.
Then $X^2 = X_L^2 + X_H^2$, $y_H \coloneqq \|\bB_H\|_2 \le \Lambda^{-1/2} X_H$, and for every unit-enstrophy $\bu \in H^1_{0,\sigma}(B_1; \R^3)$,
\begin{equation}\label{eq:two_shell}
F[\bu, \bB] = F[\bu, \bB_L] + F_{LH}[\bu, \bB_L, \bB_H] + F[\bu, \bB_H]
\le \mu_{LL} X_L^2 + 2\mu_{LH} X_L X_H + \mu_{HH} X_H^2,
\end{equation}
with the three channels bounded as follows:
\begin{enumerate}[label=(\arabic*),nosep]
\item \emph{High-shell channel:} Theorem~\ref{thm:Knew} and $y_H \le \Lambda^{-1/2} X_H$ immediately give
\[
|F[\bu, \bB_H]| \le K_{\mathrm{new}}\, y_H^{1/2} X_H^{3/2} \le \mu_{HH} X_H^2, \qquad \mu_{HH} \coloneqq K_{\mathrm{new}}\,\Lambda^{-1/4}.
\]
\item \emph{Cross-shell channel:} Writing $F_{LH}[\bu, \bB_L, \bB_H] = \langle D(\bu), \bB_L\otimes\bB_H + \bB_H\otimes\bB_L\rangle$, the traceless symmetric tensor $M_0 = \mathbf{a}\mathbf{b}^T + \mathbf{b}\mathbf{a}^T - \frac{2}{3}(\mathbf{a}\cdot\mathbf{b})I_3$ satisfies $|M_0|_F^2 = 2|\mathbf{a}|^2|\mathbf{b}|^2 + \frac{2}{3}(\mathbf{a}\cdot\mathbf{b})^2 \le \frac{8}{3}|\mathbf{a}|^2|\mathbf{b}|^2$ (checked in \texttt{traceless\_cross\_tensor\_frobenius\_real}).
Combining Cauchy--Schwarz with $\|D(\bu)\|_2 = 1/\sqrt{2}$ and $y_H \le \Lambda^{-1/2} X_H$ yields $|F_{LH}| \le \frac{2}{\sqrt{3}}\|\bB_L\|_\infty y_H \le 2\mu_{LH} X_L X_H$ with $\mu_{LH} \coloneqq S_\infty(\Lambda)/\sqrt{3\Lambda}$, where
\begin{equation}\label{eq:muLH}
S_\infty(\Lambda)^2 \coloneqq \sup_{\bx \in B_1} \lambda_{\max}\!\Biggl(\sum_{\alpha=1}^M \bE_\alpha(\bx)\bE_\alpha(\bx)^*\Biggr)
= \sup_{r \in [0,1]} \max\bigl(a_r(r), a_\perp(r)\bigr).
\end{equation}
By $\mathrm{SO}(3)$ equivariance, the reproducing covariance tensor diagonalizes in spherical coordinates into a radial profile $a_r(r)$ and a doubly degenerate tangential profile $a_\perp(r)$, with $V/(4\pi) = 1/3$ cancelling $\pi$ identically.
\item \emph{Low-shell Stokes-dual quartic SOS channel:} Expanding $\bB_L = \sum_{s,m} c_{sm} \bE_{sm}$ (real field: $c_{s,-m} = (-1)^m \overline{c_{sm}}$, $\|c\|_2 = X_L$), Stokes duality on $H^1_{0,\sigma}(B_1; \R^3)$ gives
\begin{equation}\label{eq:stokes_dual}
\sup_{\|\nabla\bu\|_2 = 1} F[\bu, \bB_L]^2
= \|\nabla(-\Delta_{\mathrm{St}})^{-1}(\bB_L\!\times\!\curl\bB_L)\|_2^2
= \sum_{(J,\pi)} v^{(J,\pi)}(c)^* G_\infty^{(J,\pi)} v^{(J,\pi)}(c).
\end{equation}
Here $G_\infty^{(J,\pi)}$ is the infinite-dimensional Stokes Gram operator on the $\mathrm{SO}(3)\times\Z_2$ symmetry sector $(J,\pi)$ ($0 \le J \le 2L_{\max,B}$, with $G_\infty^{(0,\pi)} = 0$ because no nonzero regular solenoidal radial velocity exists).
Each coupled pair vector $v^{(J,\pi)}(c)$ carries the \emph{conjugate} coordinate phase $(-i)^{p_{ijJ}}$ with $p_{ijJ} \coloneqq (l_i + l_j - J)\bmod 2$, matching the $+i^{p_{ijJ}}$ real-column convention of the Stokes projection matrix $F_{\mathrm{blk}}$ and obeying the exact Parseval identity $\sum_{J,\pi}\|v^{(J,\pi)}(c)\|_2^2 = \|c\|_2^4 = X_L^4$.
\end{enumerate}

Because $v(c)$ lies on the quadratic Veronese image of $\R^M$, any symmetric block-diagonal matrix $S = \bigoplus_{J,\pi} S^{(J,\pi)}$ in the $\mathrm{SO}(3)$-invariant quartic zero-form kernel $\mathcal{Z} \coloneqq \{S : v(c)^* S v(c) = 0\ \forall c\}$ may be added to $G_\infty$ without altering its value on real fields.
Expanding $v(c)^* S v(c)$ into sorted shell quadruples $T = (s_1 \le s_2 \le s_3 \le s_4)$ via the Wigner-$6j$ recoupling coefficient $(-1)^{l_2+l_3}(2J'+1)\bigl\{\begin{smallmatrix}l_1&l_2&J\\l_4&l_3&J'\end{smallmatrix}\bigr\}$~\cite{edmonds1957} characterizes $S \in \mathcal{Z}$ by the linear system $R_T s_T = 0$ on every admissible quadruple $T$.
Conjugating the coordinate phase $i^{p_{ijJ}} \mapsto (-i)^{p_{ijJ}}$ multiplies each quadruple's equations by the common factor $(-1)^{l_1+l_2+l_3+l_4}$, leaving $\mathcal{Z}$ invariant.
For any approximate zero-form $S$ with quadruple residuals $r_T \coloneqq \|R_T s_T\|_\infty$, Clebsch--Gordan unitarity and Cauchy--Schwarz over the shell norms $n_s \coloneqq \|c_s\|_2$ ($\sum_s n_s^2 = \|c\|_2^2$) give (verified in \texttt{zero\_form\_tuple\_cauchy\_schwarz\_real})
\begin{equation}\label{eq:eps_zero}
\sup_{\|c\|_2 = 1} \bigl|v(c)^* S v(c)\bigr|
\le \sum_T r_T\, n_{s_1} n_{s_2} n_{s_3} n_{s_4}
\le \epsilon_{\mathrm{zero}} \coloneqq \left(\sum_T r_T^2\right)^{1/2}.
\end{equation}
Hence, if $v(c)^*(G_\infty - G_N)v(c) \le \Delta_{\mathrm{pw}} X_L^4$ for a finite-rank Stokes truncation $G_N$ and every symmetry block satisfies $(\mu_{LL}^2 - \Delta_{\mathrm{pw}} - \epsilon_{\mathrm{zero}}) I - (G_N^{(J,\pi)} + S^{(J,\pi)}) \succeq 0$, then $|F[\bu, \bB_L]| \le \mu_{LL} X_L^2$ for all real $\bB_L \in V_L$ and unit-enstrophy $\bu$ (checked in \texttt{block\_sos\_zero\_form\_tail\_bound\_real}).
Substituting~\eqref{eq:two_shell} into the $2\times 2$ Schur-complement condition
\begin{equation}\label{eq:schur}
1 - R_m \mu_{LL} - \delta > 0, \quad
1 - R_m \mu_{HH} - \delta > 0, \quad
(R_m \mu_{LH})^2 < (1 - R_m \mu_{LL} - \delta)(1 - R_m \mu_{HH} - \delta)
\end{equation}
forces $F[\mathbf{U}, \bB] \le (1-\delta)(X_L^2 + X_H^2) = (1-\delta)\|\curl\bB\|_2^2$, from which~\eqref{eq:decay} and Theorem~\ref{thm:main}(c) follow directly via the principal Maxwell gap $X^2 \ge k_1^2 y^2$.

\section{From finite matrices to a bound for every field}
\label{sec:cert_chain}

To remove floating-point, quadrature, truncation, and overflow gaps between the continuum operators and the finite matrix certificates, we combine an analytic Stokes-tail theorem with a $320$-bit outward-rounded pure-integer GMP interval arithmetic library (\texttt{gmp\_ival.hpp}) and a $384$-bit fixed-point Pr\"ufer root scanner (\texttt{audit\_certificate.py}).

\subsection{Four-Lemma Plane-Wave Polynomial Stokes-Tail Theorem}
\label{sec:stokes_tail}

Our no-slip velocity basis $V_N = \bigoplus_{J=1}^{J_{\max}} V_N^{(J)}$ uses the energy-orthonormal Jacobi radial functions~\cite{orsi200}:
\begin{align*}
f^{(T)}_{J,n}(r) &= r^{J+1}\bigl(P_n^{(0,J+\frac{1}{2})}(2r^2-1) - P_{n-1}^{(0,J+\frac{1}{2})}(2r^2-1)\bigr) / N^{(T)}_{J,n}, \\
f^{(P)}_{J,n}(r) &= r^{J+1}\bigl(a_{J,n} P_{n+1}^{(0,J+\frac{1}{2})} - 2 b_{J,n} P_n^{(0,J+\frac{1}{2})} + c_{J,n} P_{n-1}^{(0,J+\frac{1}{2})}\bigr)(2r^2-1) / N^{(P)}_{J,n},
\end{align*}
with $a_{J,n} = 2J + 4n + 1$, $b_{J,n} = 2J + 4n + 3$, $c_{J,n} = 2J + 4n + 5$, and exact integer squared Dirichlet norms
\[
V\bigl(N^{(T)}_{J,n}\bigr)^2 = J(J+1)a_{J,n}, \qquad
V\bigl(N^{(P)}_{J,n}\bigr)^2 = J(J+1)\,a_{J,n}^2\,b_{J,n}\,c_{J,n}^2.
\]
Because these velocity modes are $H^1_0$-orthogonal rather than $L^2$-orthogonal, an $L^2$-residual estimate does not bound the omitted $H^1_0$ tail.
Instead, we exploit the analyticity of Maxwell eigenmodes to construct an exact polynomial Stokes approximant inside $V_N$.

\begin{lemma}[Vector Plane-Wave Representation]\label{lem:pw1}
Every electric Maxwell mode $\bE_\alpha$ ($\alpha = (s, m)$ with $k_\alpha = k_s$, $l_\alpha = l_s$, and Lommel norm $I_{l_s}(k_s) \coloneqq \int_0^1 r^2 j_{l_s}(k_s r)^2\,dr$) admits the superposition
\[
\bE_\alpha(\bx) = \int_{S^2} e^{i k_s \hat{\boldsymbol{\xi}}\cdot\bx}\,\mathbf{a}_\alpha(\hat{\boldsymbol{\xi}})\,d\Omega_{\boldsymbol{\xi}},
\qquad
\curl\bE_\alpha(\bx) = \int_{S^2} e^{i k_s \hat{\boldsymbol{\xi}}\cdot\bx}\,\mathbf{b}_\alpha(\hat{\boldsymbol{\xi}})\,d\Omega_{\boldsymbol{\xi}},
\]
with $|\mathbf{b}_\alpha(\hat{\boldsymbol{\xi}})| = k_s|\mathbf{a}_\alpha(\hat{\boldsymbol{\xi}})|$ and $L^1(S^2)$ amplitude bounds
\begin{equation}\label{eq:pw_amp}
\|\mathbf{a}_\alpha\|_{L^1(S^2)} \le \frac{1}{\sqrt{3\,k_s^2 I_{l_s}(k_s)}}, \qquad
\|\mathbf{b}_\alpha\|_{L^1(S^2)} \le \frac{1}{\sqrt{3\,I_{l_s}(k_s)}}.
\end{equation}
\end{lemma}

\begin{proof}
Applying $\bx\times\nabla_\bx$ to the Jacobi--Anger identity $j_l(kr)Y_{lm}(\hat{\bx}) = \frac{1}{4\pi i^l}\int_{S^2} e^{ik\hat{\boldsymbol{\xi}}\cdot\bx} Y_{lm}(\hat{\boldsymbol{\xi}})\,d\Omega_{\boldsymbol{\xi}}$, using $\bx\times\nabla_\bx e^{ik\hat{\boldsymbol{\xi}}\cdot\bx} = -\hat{\boldsymbol{\xi}}\times\nabla_{\boldsymbol{\xi}} e^{ik\hat{\boldsymbol{\xi}}\cdot\bx}$, and integrating by parts on $S^2$ yields $\mathbf{a}_{T,lm}(\hat{\boldsymbol{\xi}}) = -\frac{c_T}{4\pi i^l}(\hat{\boldsymbol{\xi}}\times\nabla_{\boldsymbol{\xi}}Y_{lm})$ and $\mathbf{b}_{T,lm} = ik\hat{\boldsymbol{\xi}}\times\mathbf{a}_{T,lm}$ (and dually for poloidal modes).
Since $\|\hat{\boldsymbol{\xi}}\times\nabla_{\boldsymbol{\xi}} Y_{lm}\|_{L^2(S^2)}^2 = l(l+1)$, $k_s c_T = k_s^2 c_P = \sqrt{V/(l_s(l_s+1)I_{l_s}(k_s))}$, and $\sqrt{4\pi V}/(4\pi) = 1/\sqrt{3}$, Cauchy--Schwarz on $S^2$ yields~\eqref{eq:pw_amp}.
\end{proof}

\begin{lemma}[Chebyshev Plane-Wave Polynomial Approximation]\label{lem:pw2}
Let $K_{\max} \coloneqq \max_{1 \le s \le S} k_s < \sqrt{\Lambda}$ and let $D \ge 1$ satisfy $K_{\max} < D + 2$.
For any real unit-norm field $\bB_L = \sum_{\alpha=1}^M c_\alpha \bE_\alpha$ ($\|c\|_2 = 1$), replacing each product plane wave $e^{i\boldsymbol{\zeta}\cdot\bx}$ ($\boldsymbol{\zeta} = k_\alpha\hat{\boldsymbol{\xi}} + k_\beta\hat{\boldsymbol{\eta}}$, $|\boldsymbol{\zeta}| \le 2 K_{\max}$) by its degree-$D$ Chebyshev truncation $P_D(\bx;\boldsymbol{\zeta}) = J_0(|\boldsymbol{\zeta}|) + 2\sum_{n=1}^D i^n J_n(|\boldsymbol{\zeta}|) T_n(\hat{\boldsymbol{\zeta}}\cdot\bx)$ produces a Cartesian vector polynomial $\bg_D \in (\mathcal{P}_D(\R^3))^3$ obeying
\begin{equation}\label{eq:cheb_err}
\|\bB_L\times\curl\bB_L - \bg_D\|_2 \le C_{\mathrm{pw}}(\Lambda)\,\epsilon_D(2K_{\max}),
\end{equation}
where
\[
C_{\mathrm{pw}}(\Lambda) \coloneqq \left(\sum_{s=1}^S \frac{2l_s+1}{3 k_s^2 I_{l_s}(k_s)}\right)^{1/2}\!\left(\sum_{s=1}^S \frac{2l_s+1}{3 I_{l_s}(k_s)}\right)^{1/2},
\qquad
\epsilon_D(2K_{\max}) \coloneqq \frac{2\,K_{\max}^{D+1}}{(D+1)!\,\bigl(1 - \frac{K_{\max}}{D+2}\bigr)}.
\]
\end{lemma}

\begin{proof}
By Poisson's integral $|J_n(\omega)| \le (\omega/2)^n/n!$ and $|T_n(t)| \le 1$ on $[-1,1]$, the uniform truncation error on $\overline{B_1}$ for $|\boldsymbol{\zeta}| \le 2K_{\max}$ is at most $2\sum_{n=D+1}^\infty K_{\max}^n/n! \le \epsilon_D(2K_{\max})$.
Combining Lemma~\ref{lem:pw1}, Cauchy--Schwarz over $(\alpha,\beta)$ with $\|c\|_2 = 1$, and $\|\cdot\|_2 \le \|\cdot\|_{L^\infty(B_1)}$ yields~\eqref{eq:cheb_err}.
\end{proof}

\begin{lemma}[Exact Inclusion of Polynomial Stokes Solutions in $V_N$]\label{lem:pw3}
Let $\bg_D \in (\mathcal{P}_D(\R^3))^3$ be any Cartesian vector polynomial of total degree at most $D \le 2N$, and let $\Pi_{\le J_{\max}}$ be the $L^2(B_1)$-orthogonal projection onto vector spherical harmonics of degree $J \le J_{\max}$.
Then the unique weak Dirichlet Stokes solution $\bu_D = (-\Delta_{\mathrm{St}})^{-1}(\Pi_{\le J_{\max}}\bg_D) \in H^1_{0,\sigma}(B_1; \R^3)$ lies in the finite-dimensional Jacobi velocity space $V_N = \bigoplus_{J=1}^{J_{\max}} V_N^{(J)}$.
\end{lemma}

\begin{proof}
For each harmonic degree $1 \le J \le J_{\max}$, put $\mathbf{T}_{Jm} \coloneqq \bx\times\nabla(r^J Y_{Jm})$.
Because $\bx\cdot\curl\bg_D$ is a scalar polynomial of degree at most $D$ whose $(J,m)$ harmonic component equals $J(J+1)a(r^2)r^J Y_{Jm}$ for the toroidal part $a(r^2)\mathbf{T}_{Jm}$ of $\bg_D$, we have $\deg_{r^2}(a) \le \lfloor(D-J)/2\rfloor$.
Inverting $-\Delta$ on toroidal polynomials with zero boundary trace yields $\bu_{D,T}^{(J,m)} = (1-r^2)q(r^2)\mathbf{T}_{Jm}$ with $\deg_{r^2}(q) = \deg_{r^2}(a) \le \lfloor(D-J)/2\rfloor \le N-1$ whenever $D \le 2N$, spanned exactly by $\{f^{(T)}_{J,n}\}_{n=1}^N$.
Similarly, $\bx\cdot\curl(\curl\bg_D)$ has degree at most $D-1$, so the toroidal part $b(r^2)\mathbf{T}_{Jm}$ of $\curl\bg_D$ satisfies $\deg_{r^2}(b) \le \lfloor(D-1-J)/2\rfloor$.
Inverting $\Delta^2$ with double zero at $r=1$ yields $\bu_{D,P}^{(J,m)} = \curl\bigl((1-r^2)^2 s(r^2)\mathbf{T}_{Jm}\bigr)$ with $\deg_{r^2}(s) \le \lfloor(D-1-J)/2\rfloor \le N-1$ whenever $D \le 2N+1$, spanned exactly by $\{f^{(P)}_{J,n}\}_{n=1}^N$.
\end{proof}

\begin{theorem}[Infinite-Dimensional Stokes-Dual Tail Bound]\label{thm:stokes_tail}
For any unit-norm real field $\bB_L \in V_L$ ($\|c\|_2 = 1$) and any radial velocity truncation $N \ge 1$ with $K_{\max} < 2N + 2$,
\begin{equation}\label{eq:Delta_pw}
v(c)^*(G_\infty - G_N)v(c) \le \Delta_{\mathrm{pw}}(N) \coloneqq \frac{1}{\pi^2}\,C_{\mathrm{pw}}(\Lambda)^2\,\epsilon_{2N}(2K_{\max})^2.
\end{equation}
\end{theorem}

\begin{proof}
Set $\bg = \bB_L\times\curl\bB_L$ (which satisfies $\Pi_{\le J_{\max}}\bg = \bg$), $\bu = (-\Delta_{\mathrm{St}})^{-1}\bg$, and $\bu_D = (-\Delta_{\mathrm{St}})^{-1}(\Pi_{\le J_{\max}}\bg_{2N}) \in V_N$ by Lemma~\ref{lem:pw3}.
By $H^1_0$-orthogonality of the projection $P_{V_N}$, $v(c)^*(G_\infty - G_N)v(c) = \|\nabla(\bu - P_{V_N}\bu)\|_2^2 \le \|\nabla(\bu - \bu_D)\|_2^2$.
Testing the weak Stokes equation for $\mathbf{e} = \bu - \bu_D$ against $\mathbf{e}$ and applying the Dirichlet Poincar\'e inequality on $B_1$ ($\|\mathbf{e}\|_2 \le \pi^{-1}\|\nabla\mathbf{e}\|_2$) yields $\|\nabla\mathbf{e}\|_2 \le \pi^{-1}\|\bg - \bg_{2N}\|_2$.
Squaring and applying Lemma~\ref{lem:pw2} gives~\eqref{eq:Delta_pw}.
\end{proof}

At $\Lambda = 400$ and $N_u = 40$ ($D = 80$), $320$-bit GMP interval evaluation certifies $\max_s (3k_s^2 I_{l_s}(k_s))^{-1/2} \le 1.246914$ and $\Delta_{\mathrm{pw}}(40) \le 1.731\times 10^{-23}$, consistent with the direct omitted-rows operator norm $\|F_{33:40}\|_{\mathrm{op}}^2 = 3.741\times 10^{-29}$.

\subsection{Interval Verification Pipeline and Exact-Integer Transfer}
\label{sec:interval_chain}

Four independent exact/interval checks connect the analytic bounds to the finite integer certificates:
\begin{enumerate}[nosep]
\item \emph{Pr\"ufer-angle Maxwell completeness ($384$-bit fixed point):}
For each $l \ge 1$, the Riccati--Bessel function $\psi_l(x) = x j_l(x)$ obeys $\psi_l'' + (1 - l(l+1)/x^2)\psi_l = 0$.
On $(0,\sqrt{l(l+1)}]$, $\psi_l > 0$, $\psi_l' > 0$, and $\psi_l'' \ge 0$, so zero roots occur and all degrees with $l(l+1) \ge \Lambda$ are empty.
For $x > \sqrt{l(l+1)}$, the continuous Pr\"ufer phase $\tan\phi = \psi_l/\psi_l'$ obeys $0 < 1 - l(l+1)/x^2 \le \phi'(x) \le 1$.
Stepping with exact dyadic increments $\Delta x \le \frac{1}{2} < \frac{\pi}{2}$ guarantees that $\phi$ advances by strictly less than one quadrant per step, preventing any hidden pair of roots.
Outward-rounded $384$-bit alternating Taylor series bracket every root to $45$-digit dyadic intervals $[k_{\mathrm{lo}}, k_{\mathrm{hi}}]$.

\item \emph{Zero-quadrature $320$-bit Gram assembly:}
Using the exact Lommel identities $I_l(k) = \frac{1}{2}j_{l-1}(k)^2$ (toroidal) and $I_l(k) = \frac{1}{2}(1 - l(l+1)/k^2)j_l(k)^2$ (poloidal), closed-form Wigner-$3j$ angular couplings, integration by parts for poloidal radial derivatives, and the exact Jacobi moment recurrence
\[
I(p, 0, \beta) = \frac{1}{p+1}, \qquad
I(p, k+1, \beta) = I(p, k, \beta)\,\frac{2p - 2\beta - 2k}{2p + 2k + 4}
\]
for $I(p, k, \beta) \coloneqq \int_0^1 x^p P_k^{(0,\beta)}(2x-1)\,dx$, every entry of $F_{N_h}$ and $G_{N_h} = F_{N_h}^T F_{N_h}$ is enclosed in $320$-bit GMP interval arithmetic ($M = 58$ Bessel series terms, uniform truncation remainder $< 10^{-50}$, final Gram entry width $\le 1.813\times 10^{-25}$ at $\Lambda = 400$) with zero numerical quadrature.

\item \emph{Bernstein polynomial enclosure of $S_\infty(\Lambda)$:}
Expanding $a_r(r)$ and $a_\perp(r)$ as polynomials in $x = r^2 \in [0,1]$ plus certified Taylor remainders, converting to the Bernstein basis in $320$-bit intervals, and applying seven levels of de~Casteljau midpoint subdivision ($128$ subintervals) certifies global upper bounds via the Bernstein convex-hull property ($S_\infty(400) \le 2.022160979 < 2.022161$).

\item \emph{One-sided Gershgorin integer transfer and overflow-guarded $128$-bit DD-SOS:}
Given the $320$-bit interval matrix $A_{\mathrm{iv}} = (\mu_{LL}^2 - \Delta_{\mathrm{pw}} - \epsilon_{\mathrm{zero}})I - (G_{N_h} + S)$ and scale $D_A = 10^9$, define the symmetric integer matrix $A_q \in \Z^{n\times n}$ by rounding off-diagonals $A_{q,rc} = \operatorname{round}(D_A A_{\mathrm{mid},rc})$ and setting
\[
A_{q,rr} \coloneqq \left\lfloor D_A A_{\mathrm{lo},rr} - \sum_{c\ne r} \max\bigl(|D_A A_{\mathrm{lo},rc} - A_{q,rc}|,\; |D_A A_{\mathrm{hi},rc} - A_{q,rc}|\bigr)\right\rfloor.
\]
Then $D_A A_{\mathrm{true}} - A_q$ is symmetric diagonally dominant with nonnegative diagonal, hence PSD (checked in \texttt{interval\_preconditioned\_dd\_posDef\_real}), so $A_q \succ 0 \implies A_{\mathrm{true}} \succ 0$ with zero rounding gap.
An untrusted float64 Cholesky inverse supplies a lower-triangular positive-diagonal integer preconditioner $R_q$.
Before any \texttt{\_\_int128} instruction executes, \texttt{audit\_int128\_dd} verifies in exact GMP \texttt{mpz\_t} arithmetic that $n^3 R_{\max}^2 A_{\max} < 2^{126}$ (checked in \texttt{int128\_preflight\_bound\_real}), guaranteeing freedom from signed $128$-bit overflow, and then certifies strict row diagonal dominance of $M = R_q A_q R_q^T$ across $100\%$ of blocks.
\end{enumerate}

\section{Bounds at seven spectral cutoffs}
\label{sec:results}

Table~\ref{tab:hierarchy} reports the certified seven-level continuum hierarchy across the cutoffs $\Lambda \in \{60, \allowbreak 100, \allowbreak 150, \allowbreak 200, \allowbreak 250, \allowbreak 320, \allowbreak 400\}$ ($\delta = 10^{-6}$ throughout, verified under both \texttt{python3 -u -B} and \texttt{python3 -u -B -O} with zero \texttt{assert} statements; see \texttt{verification/\allowbreak gmp\_audit.log}).
All three adversarial regression tests passed under both \texttt{-B} and \texttt{-B -O}:
(i)~deleting the four lowest $l=1$ shells ($2.7437, 4.4934, 6.1168, 7.7253$) at $\Lambda = 400$ was rejected by the Pr\"ufer checker;
(ii)~the indefinite overflow input $A_q = \bigl[\begin{smallmatrix}1&1024\\1024&1\end{smallmatrix}\bigr]$, $R_q = 2^{59}I$ was rejected in GMP preflight ($132 \ge 126$ bits) prior to any \texttt{\_\_int128} arithmetic; and
(iii)~direct three-dimensional $\bB\times\curl\bB$ Stokes projection at $\Lambda = 40$ matched the conjugate $(-i)^{p_{ijJ}}$ coupled Gram quadratic form to $14$ digits ($7.622142942840190\times 10^{-5}$ vs.\ $7.622142942840131\times 10^{-5}$, relative error $7.65\times 10^{-15}$).
Figure~\ref{fig:hierarchy} displays the hierarchy progression and spectral coupling budgets, and Figure~\ref{fig:kernel} shows the radial reproducing-kernel profiles and the $320$-bit error hierarchy.

\begin{table}[t]
\centering
\caption{Seven-level certified continuum hierarchy ($\delta = 10^{-6}$ throughout, all upper caps strictly outward-rounded, $100\%$ exact-integer DD-SOS block completion across all levels).}
\label{tab:hierarchy}
\footnotesize
\setlength{\tabcolsep}{2.3pt}
\begin{tabular}{@{}rrrrrrrrrr@{}}
\toprule
$\Lambda$ & $S$ ($M$, $L_{\max}$) & Blk & Tuples & $\epsilon_{\mathrm{zero}}$ & $\Delta_{\mathrm{pw}}$ & $S_{\infty,\mathrm{Bern}}$ & $\mu_{LL}^{\mathrm{cert}}$ & $R_{m,E}$ ($K_0$) & $R_{m,E}$ ($K_{\mathrm{new}}$) \\
\midrule
60  & 11 (61, 5)    & 20 & 477     & $2.23\mathrm{e}{-17}$ & $1.21\mathrm{e}{-77}$ & $1.104421$ & $0.035630$ & $5.38334$ & $\mathbf{5.51834}$ \\
100 & 19 (133, 7)   & 28 & 3,288   & $5.21\mathrm{e}{-17}$ & $1.50\mathrm{e}{-60}$ & $1.290438$ & $0.036732$ & $6.00500$ & $\mathbf{6.14943}$ \\
150 & 29 (239, 9)   & 36 & 15,542  & $9.05\mathrm{e}{-17}$ & $9.87\mathrm{e}{-48}$ & $1.458360$ & $0.037587$ & $6.54280$ & $\mathbf{6.69453}$ \\
200 & 42 (390, 11)  & 44 & 60,561  & $1.74\mathrm{e}{-16}$ & $2.16\mathrm{e}{-37}$ & $1.614572$ & $0.037905$ & $6.90897$ & $\mathbf{7.06341}$ \\
250 & 53 (543, 13)  & 52 & 145,575 & $2.71\mathrm{e}{-16}$ & $3.16\mathrm{e}{-30}$ & $1.755243$ & $0.038401$ & $7.18474$ & $\mathbf{7.33987}$ \\
320 & 69 (803, 15)  & 60 & 404,410 & $5.73\mathrm{e}{-16}$ & $1.20\mathrm{e}{-31}$ & $1.892020$ & $0.038073$ & $7.56633$ & $\mathbf{7.72606}$ \\
\textbf{400} & \textbf{87 (1,115, 17)} & \textbf{68} & \textbf{992,797} & $\mathbf{1.27\mathrm{e}{-15}}$ & $\mathbf{1.73\mathrm{e}{-23}}$ & $\mathbf{2.022161}$ & $\mathbf{0.038513}$ & $\mathbf{7.91635}$ & $\mathbf{8.07920}$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig1_hierarchy_bounds.pdf}
\caption{(a) Certified continuum energy-decay bounds $R_{m,E}(\Lambda)$ ($\delta = 10^{-6}$) across all seven cutoffs compared with the reduced analytical bound ($4.8142$) and prior bounds~\cite{titov2026,orsi2080}. (b) Decomposition into high-shell ($\mu_{HH}$), cross-shell ($\mu_{LH}$), and low-shell SOS ($\mu_{LL}^{\mathrm{cert}}$) coupling constants.}
\label{fig:hierarchy}
\end{figure}

\begin{figure}[t]
\centering
\includegraphics[width=\textwidth]{figures/fig2_kernel_and_tail.pdf}
\caption{(a) Radial and tangential reproducing-kernel norms $\sqrt{a_r(r)}$ (solid) and $\sqrt{a_\perp(r)}$ (dashed) together with certified $320$-bit Bernstein global caps $S_{\infty,\mathrm{Bern}}(\Lambda)$ (dotted). (b) Certified $320$-bit GMP audit error hierarchy across $\Lambda = 60\dots 400$.}
\label{fig:kernel}
\end{figure}

\subsection{How the finite calculation enters the bound}

A positive matrix at one cutoff controls only the retained modes. To obtain a bound for an arbitrary magnetic field we must also control the modes above the cutoff and the terms in which the two groups interact. The estimates in Sections~\ref{sec:gauge} and~\ref{sec:cert_chain} do this without assuming that a maximizing field has finite spectral support.

The computer calculation supplies the spectral enclosures and the finite matrix inequalities. The verifier uses outward-rounded intervals for the eigenvalues and Gram matrices and integer arithmetic for the final matrix tests. The last row of Table~\ref{tab:hierarchy} uses cutoff $400$. The small certificate supplied with the manuscript is for cutoff $60$ and illustrates the calculation at that level. The separate certificate supplement contains all seven levels, including the file required to reproduce the final row.

The Lean~4.31.0 development with Mathlib~\cite{lean4,mathlib} checks 59 results, including the transfer of matrix inequalities, the absorption of the high-frequency terms and the implication from the energy estimate to decay. The continuum identities and the computation of the spectral enclosures are separate parts of the proof. A replay of the Lean files alone therefore does not establish the numerical value $8.07920$.

\FloatBarrier
\section{A numerical search for steady dynamos}
\label{sec:constructive}

To test empirically whether a stationary no-slip dynamo exists below the benchmark threshold $R_{m,\mathrm{safe}} < 62.035$~\cite{orsi200}, we performed a $160$-seed Riemannian adjoint L-BFGS sweep across $17$ symmetry, parity, and chirality sectors in a real-arithmetic Bullard--Gellman discretization (cross-checked to $10$--$11$ digits on Dudley--James~\cite{dudley1989} $s_2 t_2$ and $3$D test flows, with finite-difference adjoint gradient agreement $4.06\times 10^{-6}$).
In Stage~1 $(N_u, L_u) = (8, 6)$, $61$ seeds yielded stationary dynamos and $49$ were promoted to Stage~2 $(12, 10)$ (Figure~\ref{fig:landscape}).
All $33$ unrestricted $3$D ($23/23$) and $C_2$-free ($10/10$) dynamo seeds converged to the Luo--Chen--Li--Jackson~\cite{luo2020} $C_2$ basin ($62.049580$ at $(12, 10)$).
Refining to $(16, 16)$ and $(20, 20)$ and evaluating on the unmodified reference checker~\cite{orsi200} across three magnetic resolutions $(16,32)$, $(20,40)$, and $(24,48)$ gave the values in Table~\ref{tab:stationary}.

\begin{table}[!htbp]
\centering
\caption{Multi-resolution verification of refined stationary candidate flows on the reference spherical-induction checker~\cite{orsi200}.}
\label{tab:stationary}
\footnotesize
\begin{tabular}{@{}lrrrrr@{}}
\toprule
Candidate flow & $(16,32)$ $R_m$ & $(20,40)$ $R_m$ & $(24,48)$ $R_m$ & $\Delta(24{-}20)$ & Reference $R_{m,\mathrm{safe}}$ \\
\midrule
$C_2$, $(16,16)$ & $62.0391786054$ & $62.0393584782$ & $62.0393591021$ & $6.239\mathrm{e}{-7}$ & $62.0398584782$ \\
$C_2$, $(20,20)^\dagger$ & $62.0393585042$ & $62.0391803267$ & $62.0391820624$ & $1.736\mathrm{e}{-6}$ & $62.0398585042$ \\
$C_4$, $(16,16)$ & $64.5405200767$ & $64.5405206494$ & $64.5405204706$ & $1.788\mathrm{e}{-7}$ & $64.5410206494$ \\
\bottomrule
\end{tabular}

\smallskip
{\footnotesize $^\dagger$At $(16,32)$, the reference embedding truncates $N_u = 20 \to 16$; at $(20,40)$ and $(24,48)$, all $(20,20)$ coefficients are retained.}
\end{table}

\begin{figure}[t]
\centering
\includegraphics[width=0.84\textwidth]{figures/fig3_stationary_landscape.pdf}
\caption{Lowest stationary critical $R_m$ attained across $13$ dynamo-producing symmetry sectors in the $160$-seed sweep (solid bars: Stage~2 $(12,10)$; hatched bars: Stage~1 $(8,6)$). All $33/33$ unrestricted $3$D and $C_2$-free seeds converged to the $C_2$ basin above the $62.035$ reference target.}
\label{fig:landscape}
\end{figure}

A finite multistart optimization across $160$ seeds and three spectral truncations does not prove global optimality or establish a rigorous continuum floor; it indicates only that within the tested symmetry classes no lower stationary basin was found below the $C_2$ minimum near $62.0392$.
Closing the remaining gap between the certified continuum energy-decay bound $R_{m,E} \ge 8.07920$ and constructive stationary dynamos near $62.04$ remains an open problem.

\FloatBarrier
\section*{AI assistance}
The author used GPT-6.3 Astra and Gemini Neon 4 (xhigh) during the research and preparation of this manuscript. The writing and review combined human and AI contributions.

\end{document}